\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=28mm,top=28mm,bottom=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Dimension-Free Quantitative Stability of Euclidean Twisted Young and Arbitrary-Skew Weyl Hausdorff-Young Inequalities},
pdfauthor={Shiwei Chen},pdfsubject={Sharp constants and Gaussian stability in harmonic analysis}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}

\newcommand{\F}{\mathcal F}
\newcommand{\pp}{\boldsymbol p}
\newcommand{\ff}{\boldsymbol f}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Stability of twisted Young and Weyl inequalities]{Dimension-Free Quantitative Stability of Euclidean Twisted Young and Arbitrary-Skew Weyl Hausdorff--Young Inequalities}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\date{December 22, 2026}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\begin{document}
\begin{abstract}
For ordered twisted convolution on Euclidean space we compare the deficit
relative to the sharp Young constant with a squared distance to compatible
Gaussians. The distance measures the functions after the Mazur map and the
skew form in the same Gaussian coordinates, in Hilbert--Schmidt norm.
The comparison holds for $k\ge3$ factors and is uniform in dimension,
in the skew form and on compact sets of interior exponents, including
exponents equal to or above two. We obtain the corresponding two-sided
estimate for the Weyl Hausdorff--Young inequality for every $1<p<2$,
including degenerate forms and ordinary Fourier transformation.
Exchanging two Gaussian increments isolates the skew form in the first
problem; stopping a Gaussian localization reduces the second to its
local variation. We also use conditioning on symmetric tensor powers to
approximate the peak of a Bargmann transform by its normalized moments,
uniformly in dimension.
\end{abstract}
\maketitle

\section{The sharp scale and the three estimates}\label{sec:statements}

A skew form may be small on every two-dimensional plane and still
decrease a Gaussian convolution by a fixed fraction of its sharp value.
The size that detects this loss is the sum of the squares of the plane
strengths. There is a second choice to make: a change of variables which
narrows the Gaussian also weakens the form. We shall minimize the two
costs together, using a single change of variables.

Throughout, $d\ge1$, $J$ is a real skew-symmetric $d\times d$ matrix,
and functions may be complex. We use unnormalized Hilbert--Schmidt norm,
so $\|M\|_{\HS}^2=\tr(M^tM)$ for a real matrix. For $1<p<\infty$ put
\[
 p'=\frac p{p-1},\qquad C_p=\left(\frac{p^{1/p}}{(p')^{1/p'}}\right)^{1/2},
 \qquad \M_p f=(\sgn f)|f|^{p/2}.
\]
Here $\sgn z=z/|z|$ for $z\ne0$ and $\sgn 0=1$. The Mazur map takes the
unit sphere of $L^p$ onto that of $L^2$. In particular the distance
between the moduli of the images is the $L^2$ distance between square
roots of probability densities.

\subsection{Ordered convolution}
Let $k\ge3$, and set
\begin{equation}\label{eq:simplex}
 1<p_i<\infty,\qquad c_i=1/p_i,\qquad t_i=1-c_i,\qquad
 \sum_{i=1}^k t_i=1,\qquad b_i=\sqrt{c_it_i}.
\end{equation}
On $\sum x_i=0$ use $d\sigma=dx_1\cdots dx_{k-1}$, solving for $x_k$.
For $\|f_i\|_{p_i}=1$ define
\begin{equation}\label{eq:young}
 \Lambda_J(\ff)=\int_{\sum x_i=0}
 e^{i\sum_{i<j}x_i^tJx_j}\prod_i f_i(x_i)\,d\sigma,\qquad
 \delta_J(\ff)=1-\frac{|\Lambda_J(\ff)|}{A_{\pp}^d},
 \quad A_{\pp}=\prod_i C_{p_i}.
\end{equation}
The phase is that of the ordered product for the multiplier
$e^{ix^tJy}$. Already for three factors it matters how the centers are
translated.

Choose $\sum_i a_i=0$ and $L\in\mathrm{GL}_d(\R)$, and write
\[
 x_i=a_i+LB_i,\qquad B_i=b_i z_i,\qquad M=L^tJL .
\]
Let $G_i$ be the probability density of $a_i+b_iLZ$ for a standard
normal vector $Z$. The linear term of the phase in \eqref{eq:young} is
$\sum_i\ell_i(B_i)$, where
\[
 \ell_i(B)=\left(\sum_{j<i}a_j-\sum_{j>i}a_j\right)^tJLB .
\]
The \emph{compatible packets} have a common slope $\xi\in\R^d$ and
independent constants $\lambda_i\in\R$:
\begin{equation}\label{eq:packets}
 g_i(x_i)=G_i(x_i)^{c_i}
       \exp i\big(\lambda_i+\xi\cdot B_i-\ell_i(B_i)\big).
\end{equation}
Thus the linear terms cancel in the product, since $\sum_i B_i=0$.
Define
\[
 D^{\mathrm Y}_J(\ff)=\inf_{a,L,\xi,\lambda}
 \left\{\|L^tJL\|_{\HS}^2+\sum_i
 \|\M_{p_i}f_i-\M_{p_i}g_i\|_2^2\right\}.
\]

\begin{theorem}[Twisted Young inequality]\label{thm:young}
For every compact subset $\mathcal K$ of the simplex \eqref{eq:simplex},
\begin{equation}\label{eq:young-comp}
 \delta_J(\ff)\asymp_{k,\mathcal K}\min\{1,D^{\mathrm Y}_J(\ff)\}
 \qquad(\pp\in\mathcal K).
\end{equation}
The constants are independent of $d$, $J$, its rank and its nonzero
singular values. The sharp bound is $A_{\pp}^d$ for every $J$. Equality
occurs exactly when $J=0$ and the functions are compatible packets.
For small positive $\delta=\delta_J(\ff)$ a single choice of packets gives
\begin{equation}\label{eq:powers}
 \|L^tJL\|_{\HS}\lesssim\sqrt\delta,\qquad
 \|f_i-g_i\|_{p_i}\lesssim\delta^{1/\max(2,p_i)}\quad(1\le i\le k).
\end{equation}
Each power in the function estimates is optimal.
\end{theorem}

The same comparison holds for the norm of the ordered convolution of
the first $k-1$ functions into $L^{p_k'}$. In its deficit replace
$|\Lambda_J|$ by that norm; in the infimum omit the last function cost
and complete the centers by $a_k=-\sum_{i<k}a_i$. Indeed,
\[
 (u*_J v)(z)=\int u(x)v(z-x)e^{ix^tJ(z-x)}\,dx .
\]
The closing multiplier at $(z,-z)$ is one. Duality and reflection give
the norm by optimizing over the last unit factor. A norming factor gives
one direction of the comparison, and the last packet of each trial
tuple gives the other.

Here is the compact-uniform conclusion at exponent two. For $k=3$,
$J=0$ and nonzero, not necessarily normalized functions put
\[
 d_{\pp}(\ff)=\inf_{\boldsymbol h}
   \max_{i=1,2,3}\frac{\|f_i-h_i\|_{p_i}}{\|f_i\|_{p_i}},
\]
where $\boldsymbol h$ runs through the extremizing triples with arbitrary
nonzero scalar factors.

\begin{corollary}[Uniformity through two]\label{cor:christ}
For every compact $K\subset(1,2]^3$ there is $c_K>0$ such that for all
admissible $\pp\in K$ and every $d$,
\[
 |\Lambda_0(\ff)|\le
 \big(A_{\pp}^d-c_K A_{\pp}^d d_{\pp}(\ff)^2\big)
 \prod_i\|f_i\|_{p_i}.
\]
\end{corollary}
\begin{proof}
The packets in \eqref{eq:packets} have a common physical modulation
and moduli proportional to $\exp(-p_i'|L^{-1}(x-a_i)|^2/2)$. This is
the orbit in \cite[(4)]{CY}, up to a common dilation. Apply
\eqref{eq:powers} to the normalized triple $\ff_{\rm norm}$ and restore
the three norms. Then $d_{\pp}(\ff)\lesssim_K
\sqrt{\delta_0(\ff_{\rm norm})}$, using $d_{\pp}\le2$ away from the
small-deficit range.
\end{proof}

Christ proved the fixed-exponent assertion up to two
\cite[pp.~262--263, Theorem~2]{CY}. His remark preceding that theorem and O'Neill's
discussion after \cite[Theorem~1.1]{ON} distinguish it from the
compact-uniform result strictly below two. Corollary~\ref{cor:christ}
supplies the missing uniformity. For fixed $d$ the coefficient has
positive infimum over $K$ on the simplex; the dimension-free coefficient
is the one in the \emph{relative} deficit.

\subsection{The Weyl transform}
Use the twisted left regular representation
\[
 (U_J(x)u)(z)=e^{ix^tJz}u(z-x),\qquad
 U_J(x)U_J(y)=e^{ix^tJy}U_J(x+y).
\]
Write $\U_J(f)=\int f(x)U_J(x)\,dx$ and use the Plancherel trace
$\tau(\U_J(f))=f(0)$ on test symbols. Write $\|B\|_{q,\tau}^q=\tau|B|^q$.
For $J=0$ these conventions give the ordinary transform
$\int f(x)e^{-ix\cdot\xi}\,dx$ with dual measure $d\xi/(2\pi)^d$.
For $1<p<2$ put
\[
 q=p',\qquad T_J=C_p^{-d}\U_J,\qquad
 g(x)=(p/(2\pi))^{d/(2p)}e^{-|x|^2/2}.
\]
The sharp transform bound recalled in Section~\ref{sec:localization}
extends $T_J$ to $L^p$. Use the following single-packet convention:
\begin{align}
 G_{a,L,\xi,c}(x)&=c\,e^{i\xi\cdot x}|\det L|^{-1/p}g(L^{-1}(x-a)),
       \quad |c|=1, \label{eq:single}\\
 D^{\mathrm H}_J(f)&=\inf_{a,L,\xi,c}
 \left\{\|\M_p f-\M_p G_{a,L,\xi,c}\|_2^2+\|L^tJL\|_{\HS}^2\right\}.
 \label{eq:hcost}
\end{align}
Here $a,\xi\in\R^d$ and $L\in\mathrm{GL}_d(\R)$.

\begin{theorem}[Weyl Hausdorff--Young inequality]\label{thm:weyl}
For $1<p<2$ and $\|f\|_p=1$,
\begin{equation}\label{eq:weyl-comp}
 1-\|T_J f\|_{q,\tau}\asymp_p\min\{1,D^{\mathrm H}_J(f)\}
\end{equation}
in every dimension and for every real skew form, including all forms
with nontrivial kernel. The sharp constant for $\U_J$ is $C_p^d$.
Equality holds exactly for $J=0$ and $f$ as in \eqref{eq:single}.
At small positive relative deficit $\delta$ there is such a packet
with $\|f-G_{a,L,\xi,c}\|_p+\|L^tJL\|_{\HS}\lesssim_p\sqrt\delta$.
The exponent $1/2$ is optimal.
\end{theorem}

For instance, an extremizing sequence with both dimension and form
varying is characterized by a choice of packets along which both costs
tend to zero. The Hilbert--Schmidt term cannot be replaced by the squared
operator norm in either theorem; see Section~\ref{sec:limits}.

\subsection{Conditioning and the Bargmann peak}
For a complex separable Hilbert space $X$, let $\V_j\subset\Sym^j X$
be closed subspaces stable under contraction: taking an inner product
in any one slot sends $\V_j$ into $\V_{j-1}$. One example is the closed
span of the $j$th tensor powers of a fixed family of vectors. A state is
a positive trace-class operator of trace one; $\omega_j$ denotes its
$j$-slot marginal. For a state on at least $r$ symmetric slots put
\[
 \sigma=\omega_1,\qquad P=\Tr\sigma^2,\qquad
 d_r(\omega)=\max_{2\le j\le r}
       \|\omega_j-\sigma\otimes\omega_{j-1}\|_{\HS}.
\]
A conditional state is obtained by measuring some slots and discarding
them, retaining the outcome. The ensemble below may depend on $\omega$.

For the harmonic application let $\gamma_s$ denote the density of
$N(0,sI_d)$ and $d\gamma(x)=\gamma_1(x)\,dx$. For $\|h\|_{L^2(\gamma)}=1$
define the squared Gaussian-window transform, its peak and moment roots by
\begin{align}
 Q(u,\xi)&=\left|\int h(x)e^{u\cdot x-i\xi\cdot x-|u|^2}\,d\gamma(x)\right|^2,
 \qquad b=\sup_{u,\xi\in\R^d}Q(u,\xi),\label{eq:window}\\
 R_n&=\left((n/\pi)^d\int_{\R^{2d}}Q(u,\xi)^n\,du\,d\xi\right)^{1/n}.
 \label{eq:moments}
\end{align}

\begin{theorem}[Symmetric conditioning and moment roots]\label{thm:conditioning}
Let $\omega$ be supported on $\V_n$ and $2\le r\le n$. For any integer
$1\le T\le 1+\lfloor(n-r)/(r-1)\rfloor$ and every $\eps>0$ there is
a finite ensemble of conditional states $\omega'$ supported on
$\V_s$ with $s\ge n-(T-1)(r-1)$, possibly varying, such that
\begin{equation}\label{eq:ensemble}
 \E\sigma'=\sigma,\qquad
 \E d_r(\omega')^2\le\frac{2(1-P)}{T}+\eps,\qquad \sigma'=\omega'_1 .
\end{equation}
For \eqref{eq:window}--\eqref{eq:moments}, in every dimension and
for every integer $n\ge1$,
\begin{align}
 R_n^n&=\int_{\R^d}\frac{|(h\gamma_1)^{*n}(x)|^2}{\gamma_n(x)}\,dx,
 \label{eq:convmoment}\\
 b\le R_n&\le b+\min\left\{\frac4{n^{1/4}},\frac{12}{b\sqrt n}\right\},
 \qquad
 b\ge\tfrac12\ \Longrightarrow\ R_n-b\le\frac{70(1-b)}{\sqrt n}.
 \label{eq:rates}
\end{align}
\end{theorem}

The factor $1-P$ in \eqref{eq:ensemble} is what gives the last
rate. In the Young problem the marginal already has high purity, and a
short projection argument suffices there. Section~\ref{sec:conditioning}
gives the general one-site estimates that pass from \eqref{eq:ensemble}
to \eqref{eq:rates} at arbitrary peak.

\subsection{Context and method}
Beckner \cite{Beckner} and Brascamp and Lieb \cite{BL} established the
sharp Euclidean constants. Christ's qualitative Young theorem
\cite{CN} and its quantitative refinement \cite{CY} concern complex
inputs. O'Neill \cite[Theorem~1.2]{ON} treated a twisted triple in fixed
even dimension on compact exponent sets strictly below two.
Theorem~\ref{thm:young} treats ordered products of all lengths in
\eqref{eq:simplex}, in odd as well as even dimensions. Its reverse estimate
measures the loss of a trial tuple on the same scale as its inverse estimate.

For general Brascamp--Lieb data Bennett and Christ
\cite[Theorem~1.2]{BC} obtained complex componentwise Gaussian stability
below two. Ammari \cite[Theorems~1.4 and 1.6]{Ammari} obtained
Hellinger stability and the component powers for nonnegative inputs
at extremizable data. Ammari and Figalli \cite[Theorem~1.1]{AF}
approximated probability densities by Gaussian tuples with controlled
deficit under a critical-subspace condition, including cases without
optimizers. These comparisons allow dependence on the datum.
We use Gaussian smoothing and Hermite expansion in this tradition.
For Young's inequality the relevant matrices act on the factor labels,
independently of the multiplicities of the Hermite spaces. A two-variable
estimate controls the truncation errors even as $p_i$ crosses two.

For complex phases we exchange the two directions of a rectangle of
Gaussian increments. This cancels the unknown phase but reverses the
skew area. The remaining rectangle measures loss of purity on a space
of functions of a sum. We use the coherent-state estimate of
Bri\"et, Castro-Silva, Walter and Witteveen \cite[Theorems~3.4 and 6.5,
Lemma~6.6]{Bri}
and Yaghubi Rad et al.\ \cite[Appendix~F]{Rad}, including their
three-axis spectrum and gradient method. Section~\ref{sec:phase}
recalls the proof in Gaussian coordinates to make the argument for
Theorem~\ref{thm:young} self-contained.

Christ \cite[Theorems~1.1--1.3]{CH} proved sharpened Hausdorff--Young
estimates in fixed Euclidean dimension. For general $J$ we use the sharp
bound and monotone localization of Qiu and Xiong \cite{QX} and the
Schatten expansion of Potapov and Sukochev \cite{PS}. The averaged
localization permits stopping at the boundary of a Gaussian neighborhood.
Inside it, two different orderings of a trace have the same leading
Gaussian correlation. This comparison controls the noncommuting part
of the Hessian, also at nonintegral $q$.

The normalization here differs from the constant-one problem on
locally compact groups \cite{Chen}. There the objects recovered are
cosets of compact open subgroups with a character. Euclidean space of
positive dimension has no such subgroup. Here the denominator is the
sharp Euclidean constant and the objects recovered are Gaussian packets.

\section{Gaussian coordinates and estimates}\label{sec:coordinates}

Unless indicated otherwise, implicit constants in the proof of
Theorem~\ref{thm:young} depend only on $k$ and $\mathcal K$. In particular
every $c_i,t_i$ is bounded away from zero.

\subsection{The constraint law}
On the constraint in \eqref{eq:young} the measure
$A_{\pp}^{-d}\prod_iG_i^{c_i}\,d\sigma$ is a probability measure.
In the $B$ coordinates its law is the centered Gaussian of covariance
\begin{equation}\label{eq:cov}
 C\otimes I_d,\qquad C=\diag(t)-tt^t,\qquad t=(t_i)_{i=1}^k.
\end{equation}
Indeed the power of $|\det L|$ cancels by $\sum c_i=k-1$. The exponent is
$-\sum_i|B_i|^2/(2t_i)$, corresponding to independent $N(0,t_i I_d)$
vectors conditioned to sum to zero. Their sum has variance one in each
direction. Thus the normalizing constant before division by $A_{\pp}^d$
is, per dimension,
\[
 \prod_i t_i^{1/2}(c_it_i)^{-c_i/2}=\prod_i C_{p_i}.
\]

Put $H=(\sqrt{t_1},\ldots,\sqrt{t_k})^\perp$ and
$u_i=\operatorname{proj}_H(e_i)/\sqrt{c_i}$. With $X$ standard Gaussian
on $H\otimes\R^d$, the vectors $Z_i=B_i/b_i$ have joint realization
$Z_i=u_i\cdot X$. The $u_i$ are unit vectors and
\begin{equation}\label{eq:frame}
 \sum_i c_i u_i u_i^t=I_H,\qquad
 \rho_{ij}=u_i^tu_j=-\sqrt{t_it_j/(c_ic_j)}\quad (i\ne j).
\end{equation}
The identity follows by compressing the coordinate resolution of the
identity to $H$. In particular $1-\rho_{ij}^2=(1-t_i-t_j)/(c_ic_j)>0$.

In any such coordinates write
\[
 F_i(z)=\frac{|f_i(a_i+b_iLz)|^{p_i}}{G_i(a_i+b_iLz)},\qquad
 \phi_i(z)=\sgn f_i(a_i+b_iLz)\,e^{i\ell_i(b_i z)} .
\]
Then $\int F_i\,d\gamma=1$. Up to a constant of modulus one the
normalized integral is $\E W\Phi$, where
\begin{equation}\label{eq:decomposition}
 W=\prod_i F_i(Z_i)^{c_i},\qquad
 \Phi=e^{i\Omega(B)}\prod_i\phi_i(Z_i),\qquad
 \Omega(B)=\sum_{i<j}B_i^t M B_j .
\end{equation}
The $i$th squared Mazur distance in this representation is
\begin{equation}\label{eq:mazur-coordinate}
 \int\left|\sqrt{F_i(z)}\,\phi_i(z)-e^{i(\lambda_i+b_i\xi\cdot z)}\right|^2
 \,d\gamma(z).
\end{equation}

\subsection{A product estimate and its two-axis consequence}
For any unit vectors $u_i$ and weights $0<c_i\le1$ satisfying
$\sum c_i u_i u_i^t\le I$, Gaussian projections as above satisfy
\begin{equation}\label{eq:product}
 \E\prod_i h_i(Z_i)^{c_i}\le\prod_i(\E h_i(Z_i))^{c_i}
 \qquad(h_i\ge0).
\end{equation}
In fact replacing $h_i$ by
\[
 P_s h_i(z)=\int h_i(e^{-s}z+\sqrt{1-e^{-2s}}\,y)\,d\gamma(y)
\]
makes the left side nondecreasing. To see this, start with smooth
bounded inputs bounded away from zero and with bounded derivatives.
Write $W_s=\prod_i(P_s h_i)(Z_i)^{c_i}$ and
$w_i=\nabla\log P_s h_i(Z_i)$. Differentiating and integrating the
Ornstein--Uhlenbeck generator $\Delta-X\cdot\nabla$ by parts gives
\[
 \frac d{ds}\E W_s
 =\E W_s\left(\sum_i c_i|w_i|^2-
       \left|\sum_i c_i u_i\otimes w_i\right|^2\right)\ge0.
\]
Indeed the difference in parentheses results from applying the
generator to the product, whose generator has integral zero. The
operator with columns $\sqrt{c_i}u_i$ is a contraction. Let $s\to\infty$
and use dominated convergence. Approximation in $L^1$ with an almost
everywhere convergent subsequence and Fatou's lemma give
\eqref{eq:product}. Telescoping, using $|a^c-b^c|\le |a-b|^c$ and
\eqref{eq:product} itself, gives continuity of the left side under
$L^1$ approximation. Thus monotonicity holds for all the stated inputs.
The path is continuous in $L^1$ and tends to the mean there, by bounded
continuous approximation and contractivity.

For a pair with scalar correlation $\rho$ the largest eigenvalue of the
sum of the two axis projections is $1+|\rho|$. Consequently
\begin{equation}\label{eq:two-axis}
 |\E v(X_1)w(X_2)|\le\|v\|_{1+|\rho|}\|w\|_{1+|\rho|}.
\end{equation}
Here the $X_i$ are jointly Gaussian with standard marginals; the same holds
after common scaling and with norms taken for the scaled law.
In particular \eqref{eq:product} gives $\E W\le1$, proving the sharp
upper bound in \eqref{eq:young}.

\subsection{Three elementary facts}\label{sec:elementary}
We collect facts used for both inequalities. First, in fixed dimension,
normalized square roots of Gaussian densities tend weakly to zero if
a covariance eigenvalue tends to zero or infinity, or if the covariance
and its inverse stay bounded and the center escapes. This remains true
with arbitrary modulations. In fact the affinity between two such
moduli, in coordinates standardizing the first, has a factor
\begin{equation}\label{eq:affinity}
 \prod_\ell\left(\frac{2s_\ell}{1+s_\ell^2}\right)^{1/2}
\end{equation}
for the relative standard deviations $s_\ell$ and a translation factor
$\exp(-\sum_\ell a_\ell^2/(4(1+s_\ell^2)))$ in the principal axes.
This follows by completing squares. On compact sets of centers and
positive definite covariances the inner product also tends to zero if
the modulation escapes, by the Gaussian Fourier transform. Testing
against fixed translates of one square root suffices: their span is
dense by Fourier uniqueness. This compactness argument will be used
only to attain minima, never to estimate their size.

Second, the orthogonal projection $\Pi_{\le2}$ onto Gaussian polynomials
of degree at most two satisfies
\begin{equation}\label{eq:low}
 \|\Pi_{\le2}(v\one_E)\|_2\le C\|v\|_2\PP(E)^{1/4}.
\end{equation}
Indeed every unit polynomial of degree at most two has bounded $L^4$
norm uniformly in dimension. Diagonalizing the real quadratic part
reduces the centered polynomial to a sum of independent variables
$a_j(Z_j^2-1)+b_j Z_j$. Each fourth moment is bounded by a constant
times the square of its variance; expanding the fourth power of the
sum gives the assertion. Add the constant term and treat real and
imaginary parts separately. Duality and Cauchy--Schwarz prove
\eqref{eq:low} without a sum over a basis.

Finally, on the unit spheres,
\begin{equation}\label{eq:inverse}
 \|f-g\|_p\lesssim_p
 \|\M_p f-\M_p g\|_2^{\min(1,2/p)}
\end{equation}
locally uniformly in $p$. For the radial map $z\mapsto(\sgn z)|z|^\alpha$
the difference at $z,w$ is bounded by $C_\alpha|z-w|^\alpha$ if
$\alpha\le1$ and by $C_\alpha|z-w|(|z|+|w|)^{\alpha-1}$ otherwise.
Use the triangle inequality if $2|z-w|\ge\max(|z|,|w|)$ and integrate
the derivative along the segment otherwise. Apply this with
$\alpha=2/p$ and use H\"older's inequality. The same argument with
$\alpha=p/2$ gives continuity of $\M_p$.

\section{Uniform control of the moduli}\label{sec:moduli}

Write $\delta_{\rm abs}=1-\E W$ and
\[
 v_i=\sqrt{F_i}-1,\qquad e^2=\sum_i c_i\|v_i\|_2^2,\qquad
 e_*=\inf_{a,L}e .
\]
The quantity $\delta_{\rm abs}$ is independent of the chart, whereas
$e$ measures distance in that chart. All function norms in this
section are for the standard Gaussian law.

\begin{proposition}\label{prop:moduli}
We have $\delta_{\rm abs}\asymp\min(1,e_*^2)$. Moreover, in any chart
with $e$ sufficiently small, $\PP(E)\lesssim e^2$ implies
$\E W\one_E\lesssim e^2$.
\end{proposition}

\begin{proof}
We first isolate the point at which uniformity at $c_i=1/2$ enters.
Fix $0<\theta<1/4$, write $w_i=v_i\one_{\{|v_i|\le\theta\}}$,
and put $l_i=(1+v_i)^{2c_i}-1$. The normalization gives
\[
 -\E l_i=\E D_{c_i}(v_i),\qquad
 D_c(x)=1+c((1+x)^2-1)-(1+x)^{2c}.
\]
For $x\ge-1$ one has $D_c(x)\asymp x^2$. Indeed strict concavity gives
positivity off zero, and the quotient by $x^2$ has positive limits
$2c(1-c)$ at zero and $c$ at infinity, uniformly on compact subintervals
of $0<c<1$. On $|x|\le\theta$ the remainder after the quadratic term
is $O(\theta x^2)$.

\smallskip
\noindent\emph{Products of errors.}
Denote the restrictions of $l_i$ to $|v_i|\le\theta$ and its complement
by $l_i^g,l_i^b$, respectively, extended by zero. We have
\begin{align*}
 l_i^g&=2c_iw_i+O(\theta|w_i|),&
 \|l_i^g\|_{1/c_i}&\lesssim_\theta e^{\min(1,2c_i)},\\
 |l_i^b|&\lesssim_\theta |v_i|^{2c_i},&
 \|l_i^b\|_{1/c_i}&\lesssim_\theta e^{2c_i},\qquad
 \|l_i^b\|_1\lesssim_\theta e^2 .
\end{align*}
The first norm uses boundedness and the $L^2$ estimate; the last
uses $|v_i|>\theta$. Since $c_i+c_j>1$ for $i\ne j$, at most one
$c_i$ is below $1/2$. In the expansion of $\prod_i(1+l_i)$, a product
of at least three errors has absolute expectation $o_\theta(e^2)$ by
\eqref{eq:product}: the sum of the corresponding $\min(1,2c_i)$ is
uniformly greater than two. A pair of bad errors costs
$O_\theta(e^{2(c_i+c_j)})$.

For a bad error at $i$ and a good one at $j$ the exponent supplied by
\eqref{eq:product} is $2c_i+\min(1,2c_j)$. Use this only for
$c_i\ge1/2+\kappa$. Choose $\kappa>0$ so small that
\[
 (1/2+\kappa)(1+\rho_*)<1,\qquad
 \rho_*=\max_{\pp\in\mathcal K,\ i\ne j}|\rho_{ij}|<1 .
\]
For the other $i$, set $a=1+|\rho_{ij}|$. As $2c_i a<2$,
$\|l_i^b\|_a\lesssim_\theta e^{2/a}$ and $\|l_j^g\|_a\lesssim e$.
The two-axis estimate \eqref{eq:two-axis} now gives exponent
$1+2/a>2$ uniformly. This recovers a strict margin on both sides of
$c_i=1/2$. Good pairs may be replaced by their linear terms at cost
$O(\theta e^2)$ by Cauchy--Schwarz.

On an event of probability $O(e^2)$ the constant term costs $O(e^2)$,
the single good terms cost $O(e^2)$ by Cauchy--Schwarz and the single
bad terms cost $O_\theta(e^2)$. All other absolute estimates still
apply, proving the event assertion with fixed $\theta$. Collecting
the signed contributions gives
\begin{align}
 \delta_{\rm abs}
 &=2\left(\sum_i c_i\|w_i\|_2^2-
           \left\|\sum_i c_i w_i(Z_i)\right\|_2^2\right)\notag\\
 &\quad+\sum_i\E D_{c_i}(v_i)\one_{\{|v_i|>\theta\}}
             +O(\theta e^2)+o_\theta(e^2).
 \label{eq:local-young}
\end{align}
In particular the upper estimate holds in every chart with small $e$.

\smallskip
\noindent\emph{Removing the Gaussian variations.}
When $e_*$ is small, a minimizing sequence keeps all individual
affinities with $|f_i|^{p_i/2}$ bounded below. Section~\ref{sec:elementary}
then gives attainment: the centers and covariances stay in a compact
set for fixed dimension and one may take $L$ positive definite.
Work at a minimizer. Differentiating the target square roots in the
original $L^2(dx)$ distance yields orthogonality of $(v_i)$, in the sum
with weights $c_i$, to
\[
 (h_i\cdot z)_i,\quad \sum_i b_i h_i=0;\qquad
 (z^tDz-\tr D)_i,\quad D=D^t\ \text{common}.
\]
Indeed the variations $a_i+\lambda b_iLh_i$ and $L(I+\lambda D)$ give,
relative to the square roots, half of the indicated polynomials.
Also $\E v_i=-\|v_i\|_2^2/2$. Replacing $v_i$ by $w_i$ changes the
projection onto degrees at most two by $O_\theta(e^{3/2})$ by
\eqref{eq:low}.

\smallskip
\noindent\emph{The gap in label space.}
On degree $j$ the quadratic form $\|\sum_i c_iw_i(Z_i)\|_2^2$ in the
coordinates $\sqrt{c_i}w_i$ has matrix
\[
 D_j=(\sqrt{c_i c_\ell}\,\rho_{i\ell}^{\,j})_{i,\ell}
\]
tensored with the identity on that Hermite degree, with $\rho_{ii}=1$.
Indeed the expectation of two generating exponentials
$e^{s\cdot Z_i-|s|^2/2}$ and $e^{t\cdot Z_\ell-|t|^2/2}$ is
$e^{\rho_{i\ell}s\cdot t}$. Comparing coefficients gives the formula.
Polynomials are dense, since a vector orthogonal to them has identically
zero Gaussian exponential transform and hence zero Fourier transform.

In degree one $D_1=I-\sqrt t\,\sqrt t^{\,t}$, writing square roots
entrywise. Its range is precisely the weighted translation space.
By \eqref{eq:frame}, $D_2\sqrt c=\sqrt c$; positivity of every entry
makes this top eigenvalue simple. The gap off this common quadratic
space is uniform by compactness. For $j\ge3$, using entrywise absolute
values,
\[
 \frac{(|D_j|\sqrt c)_i}{\sqrt{c_i}}
 \le c_i+\rho_*(1-c_i)<1 .
\]
The weighted row bound gives the desired uniform gap in all higher
degrees. The degree-zero term, possibly negative in
\eqref{eq:local-young}, has size $O_\theta(e^3)$. Thus the bracket in
that formula controls $\sum c_i\|w_i\|_2^2$ up to a constant factor
and an $O_\theta(e^3)$ error. Positivity on the discarded sets controls
the rest. Choose $\theta$ small and then $e$ small. This proves
$\delta_{\rm abs}\gtrsim e_*^2$ in a dimension-independent neighborhood.

\smallskip
\noindent\emph{Passing to all inputs.}
Keep one chart fixed and replace $F_i$ by $P_sF_i$, giving physical
densities $G_i P_sF_i$ in those coordinates. The infimum distance $e_*$
is continuous along this path by $L^1$ continuity,
$|\sqrt a-\sqrt b|^2\le|a-b|$, and the triangle inequality for distance
to a set. It tends to zero. Meanwhile $\delta_{\rm abs}$ never increases.
A path beginning outside the local neighborhood must cross its
boundary, where the deficit has a fixed positive lower bound. The
upper estimate elsewhere uses $\delta_{\rm abs}\le1$.
\end{proof}

\section{Skew area and the recovery of a common character}\label{sec:phase}

Suppose $\delta=\delta_J(\ff)$ is small. Since
$0\le\delta_{\rm abs}\le\delta$, work in a minimizing chart of
Proposition~\ref{prop:moduli}, so $e^2\lesssim\delta$. Rotating a
constant phase gives $\E W|1-\Phi|^2=2(\delta-\delta_{\rm abs})$.
Outside an event of probability $O(e^2)$ every $\sqrt{F_i}\ge1/2$,
so $W$ is bounded below there. On the event use $|1-\Phi|\le2$. Thus
\begin{equation}\label{eq:unweighted}
 \E|1-\Phi|^2\lesssim\delta .
\end{equation}

\subsection{An exchange of two increments}
Fix three distinct labels $i,j,l$. In label space put
$v=e_i-e_j$, $w=e_i-e_l$. For $x\perp{\bf1}$ we have
$x^tCx=\min_a\sum_i t_i(x_i-a)^2\ge t_*|x|^2$ with $t_*=\min_i t_i$.
Set $N=\lceil4/t_*\rceil$ and $\lambda=b_i/\sqrt N$. Then
\begin{equation}\label{eq:resample}
 B=R+\lambda(v\otimes U+w\otimes V)
\end{equation}
has law \eqref{eq:cov} for independent standard $d$-dimensional
Gaussians $U,V$ and an independent centered Gaussian $R$ of covariance
$(C-\lambda^2(vv^t+ww^t))\otimes I_d$. The latter is nonnegative:
the subtraction vanishes on the constant line and its norm is at most
$4\lambda^2\le t_*$. Both $N$ and $\lambda^{-1}$ are uniformly bounded.

With $U',V'$ independent copies and $R$ fixed in all four arguments
write
\[
 \mathcal D F=F(U,V)F(U',V')\overline{F(U,V')F(U',V)} .
\]
The $L^2$ triangle inequality gives
$\E|1-\mathcal D\Phi|^2\le16\E|1-\Phi|^2$. Each unknown phase except
the $i$th depends on at most one increment. Consequently
\begin{align}
 \mathcal D\Phi&=D\,e^{i\kappa\lambda^2(U-U')^tM(V-V')},\qquad
 D=\mathcal D\big[\phi_i(R_i/b_i+(U+V)/\sqrt N)\big],\label{eq:rect}\\
 \kappa&=\sum_{a<b}(v_a w_b-w_a v_b)\in\{-1,1\}.\notag
\end{align}
For $i<j<l$ the three minors are $1,-1,1$, and permuting the three
labels multiplies their sum by the sign.

Interchange $(U,U')$ and $(V,V')$. The two mixed arguments in $D$
exchange places, so $D$ is unchanged pointwise. The skew area changes
sign. Dividing the two rectangle products therefore gives a phase
with twice the area and squared distance $O(\delta)$ from one.
The differences have independent $N(0,2I_d)$ laws. Integrating first
in $U-U'$ yields
\[
 1-O(\delta)\le
 \E e^{-4\lambda^4|M(V-V')|^2}
 =\det(I+16\lambda^4 M^tM)^{-1/2}.
\]
The determinant is at least $1+16\lambda^4\|M\|_{\HS}^2$. We have proved
\begin{equation}\label{eq:skew-bound}
 \|M\|_{\HS}^2\lesssim\delta,\qquad
 \E|1-D|^2\lesssim\delta,\qquad
 \E\left|1-\prod_i\phi_i(Z_i)\right|^2\lesssim\delta .
\end{equation}
Indeed the exponent in \eqref{eq:rect} has second moment
$4\lambda^4\|M\|_{\HS}^2$. Also
$\E|B_a^tMB_b|^2=(C_{aa}C_{bb}-C_{ab}^2)\|M\|_{\HS}^2$ by conditioning
one Gaussian on the other and using skew symmetry. This bounds
$\E|\Omega|^2$ and proves the last assertion. The exchange has thus
separated the form from arbitrary measurable phases.

\subsection{The coherent-state estimate in Gaussian coordinates}
In $X=L^2(\gamma)$ use the spaces and normalized exponentials
\begin{align}
 \V_s&=\left\{H\left(\frac{z_1+\cdots+z_s}{\sqrt s}\right):H\in X\right\}
       \subset X^{\otimes s},\label{eq:sumspace}\\
 S&=\{c\exp(a\cdot z-|\re a|^2):a\in\C^d,\ c\in\T\}.\notag
\end{align}
Here the dot product in the exponent is bilinear. These spaces are
closed isometric images. They are the closed spans of the powers of
$S$: in the sum variable the parameter is multiplied by $\sqrt s$,
and purely imaginary exponentials are already total by Fourier
uniqueness. In particular contractions preserve the family. For a unit
vector $x$ write $b(x)=\sup_{s\in S}|\langle s,x\rangle|^2$.

\begin{remark}[The two-copy estimate of Bri\"et et al.\ and Yaghubi Rad et al.]
Let $P_2$ project onto $\V_2$. Under the Hermite--Fock identification
the coherent-state bound of \cite[Theorems~3.4 and 6.5, Lemma~6.6]{Bri}
and \cite[Lemma~F.6, Theorem~F.7, (F.29)--(F.37)]{Rad} reads
\begin{equation}\label{eq:coherent}
 1-b(x)\le4\big(1-\langle x^{\otimes2},P_2x^{\otimes2}\rangle\big).
\end{equation}
We include their spectral and gradient argument in this realization.
\end{remark}

On three copies let $P_{ij}$ apply $P_2$ on slots $i,j$, and set
$T=(P_{12}+P_{13}+P_{23})/3$. Each projection integrates out the
normalized difference of its two arguments. On Hermite tensors this
acts by the corresponding tensor power of the orthogonal projection
removing the difference line in label space. This follows by conditioning
the Gaussian generating exponential of Section~\ref{sec:moduli}.
Decompose label space into the uniform line and its orthogonal plane.
At plane degree $m>0$ the three allowed plane axes are the permutations
of $(1,1,-2)/\sqrt6$. The three range isometries have cross Gram
operators $(-1/2)^m I$ on the symmetric power of the physical directions,
with the uniform-coordinate part free. The nonzero spectrum of the
average is therefore contained in
\[
 \left\{\frac{1+2(-1/2)^m}{3},\ \frac{1-(-1/2)^m}{3}\right\}
 \subset[0,1/2].
\]
Indeed the sum of the range projections and the block Gram matrix have
the same nonzero spectrum. At plane degree zero $T=I$. It follows that
$(T-I)(T-I/2)\ge0$.

Put $p=\|P_2 x^{\otimes2}\|^2$ and
$y=(I\otimes\langle x|)P_2x^{\otimes2}$. On the unit sphere viewed
as a real manifold, $\nabla p=4(y-px)$. On $x^{\otimes3}$ the first
two moments of $T$ are $p$ and $(p+2\|y\|^2)/3$: contract the two
unshared slots for each off-diagonal term. The spectral inequality
now gives $\|y\|^2\ge(7p-3)/4$, hence
\[
 \|\nabla p\|^2\ge16(p-3/4)(1-p).
\]
Starting at $p_0>3/4$, gradient ascent exists globally since the field
is tangent, bounded and Lipschitz on the sphere by its multilinear
formula. Along it $\dot p=\|\nabla p\|^2$, so $p$ tends to one. The
length is at most
\[
 \int_{p_0}^1\frac{du}{4\sqrt{(u-3/4)(1-u)}}
 =\tfrac12\arcsin(2\sqrt{1-p_0})\le2\sqrt{1-p_0}.
\]
The path converges in norm to a vector whose square belongs to $\V_2$.

To identify the limit, let $x$ be any such unit vector. Its entire
transform $F(z)=\int x(X)e^{z\cdot X-z\cdot z/2}\,d\gamma(X)$ satisfies
$F(z)F(w)=F(z+w)F(0)$ by conditioning on the sum. If $F(0)=0$, this
would imply $F\equiv0$, contradicting Fourier uniqueness. Differentiation
at $w=0$ shows that $F/F(0)$ is an exponential of a linear function.
Gaussian integration and injectivity give the stated form of $x$.
The converse follows from \eqref{eq:sumspace}. Infidelity is bounded by
the squared distance of unit vectors, so the length bound proves
\eqref{eq:coherent}. For $p_0\le3/4$ it is immediate.

\subsection{From a rectangle to a marginal}
For each $i$ let
\[
 \Psi(z_1,\ldots,z_N)=\phi_i\left(\frac{z_1+\cdots+z_N}{\sqrt N}\right)
 \in\V_N .
\]
This is a unit vector of modulus one. Since $R_i/b_i$ in
\eqref{eq:resample} has variance $1-2/N$, the middle estimate in
\eqref{eq:skew-bound} applies to the rectangle which independently
resamples any two slots, all others fixed in common.

Write $\Psi(x,y)$ with $x$ the first slot and $y$ the remaining ones,
and $d(y)=\Psi(x,y)\overline{\Psi(x',y)}$. To compare $d(y)$ and
$d(y')$, replace the coordinates of $y$ successively by those of $y'$.
The product of the $N-1$ ratios of consecutive values is exactly
$d(y)\overline{d(y')}$. Each intermediate tuple has independent standard
coordinates. The $L^2$ triangle inequality therefore gives
\[
 \E|1-d(y)\overline{d(y')}|^2\lesssim(N-1)^2\delta .
\]
Let $\sigma$ be the one-site marginal of $\Psi\Psi^*$. Its kernel at
$x,x'$ is $\E_y d(y)$. Integrating first in $y,y'$ shows that the left
side is $2(1-\Tr\sigma^2)$, so $1-\Tr\sigma^2\lesssim\delta$.

Here a direct argument suffices. Let $q$ be a leading unit eigenvector
of $\sigma$ with eigenvalue $\alpha\ge\Tr\sigma^2$. The two-site
marginal is supported on $\V_2$ and has overlap at least
$1-2(1-\alpha)$ with $q^{\otimes2}$ by the union bound for commuting
projections. Since this marginal is bounded by $P_2$,
\eqref{eq:coherent} gives $1-b(q)\le8(1-\alpha)$. In particular
\[
 1-\sup_{s\in S}\langle s,\sigma s\rangle
 \le 1-\alpha b(q)\le9(1-\Tr\sigma^2).
\]
Use the same approximating $s$ on every slot. The projection union
bound gives
\[
 1-|\langle s^{\otimes N},\Psi\rangle|^2
 \le N(1-\langle s,\sigma s\rangle).
\]
Passing to the sum variable, optimizing the constant phase and removing
the modulus of the exponential gives
\begin{equation}\label{eq:characters}
 \|\phi_i-e^{i(\lambda_i+\eta_i\cdot z)}\|_2^2\lesssim\delta .
\end{equation}
Indeed the distance of the modulus from one is at most the original
distance. For positive deficit absorb an arbitrarily small approximation
error. For zero deficit character rays are closed, since the modulus
of the inner product of characters is $e^{-|\eta-\eta'|^2/2}$.

\subsection{Synchronization and the reverse bound}
By \eqref{eq:skew-bound} and \eqref{eq:characters} the characteristic
function at one of $\sum_i\eta_i\cdot Z_i$ has modulus at least
$1-O(\delta)$. Its variance is therefore $O(\delta)$. By \eqref{eq:cov},
\begin{equation}\label{eq:sync}
 \Var\left(\sum_i\eta_i\cdot Z_i\right)
 =\sum_i\frac{|\eta_i|^2}{c_i}
  -\left|\sum_i\sqrt{t_i/c_i}\,\eta_i\right|^2
 =\min_{\xi}\sum_i\frac{|\eta_i-b_i\xi|^2}{c_i}.
\end{equation}
Replacing the slopes by $b_i\xi$ costs $O(\delta)$ in squared norm.
Equations \eqref{eq:mazur-coordinate} and \eqref{eq:skew-bound}, with
Proposition~\ref{prop:moduli}, prove the lower estimate for the deficit.
The cap handles deficits outside the small range.

Conversely let $D$ be the cost of any trial tuple, with $D$ small.
Taking absolute values in \eqref{eq:mazur-coordinate} gives $e^2\lesssim D$;
the triangle inequality gives a total unweighted squared phase error
$O(D)$. The common slope cancels. The second moment estimate for
$\Omega$ therefore gives $\E|\Phi-e^{i\sum_i\lambda_i}|^2\lesssim D$.
On $\max_i|v_i|\le1/2$ the weight $W$ is bounded above. Its integral
on the complement is $O(e^2)$ by Proposition~\ref{prop:moduli}.
Taking the rotated real part gives
\[
 \delta\le\delta_{\rm abs}
       +\tfrac12\E W|\Phi-e^{i\sum_i\lambda_i}|^2\lesssim D.
\]
This proves \eqref{eq:young-comp}. Equality forces $M=0$, hence $J=0$,
and exact agreement with the packets. Conversely these packets attain
equality for $J=0$. For any fixed $J$ use $L=\eps I$ and let $\eps$
decrease to zero to see sharpness. Applying \eqref{eq:inverse} gives
\eqref{eq:powers}. The examples in Section~\ref{sec:limits} prove its
optimality.

\section{Conditioning on symmetric powers}\label{sec:conditioning}

For the moment problem we need a one-site estimate even when purity
is small. The aim is to retain the support constraint on every branch
and the one-site marginal on average. For comparison, the bosonic
de Finetti estimate of Granha Jeronimo, Wu and Xu
\cite[Theorem~6.1]{JWX} approximates a two-site marginal by a separable
mixture in Hilbert--Schmidt norm. Here we estimate correlations of the
conditional states themselves, with a gain depending on the initial
purity.

\subsection{The conditional gain}
We first prove \eqref{eq:ensemble}. For a state $\xi$ on $X\otimes B$
with marginals $\sigma,\lambda$ put
$D=\xi-\sigma\otimes\lambda$. Diagonalize $\lambda$ with eigenvalues
$p_i$ and let $D_{ij}$ be the corresponding operator blocks on $X$.
Take a finite set $I$ of mass $w=\sum_{i\in I}p_i>0$ such that
\[
 \sum_{i,j\in I}\|D_{ij}\|_{\HS}^2\ge\|D\|_{\HS}^2-\eps .
\]
For a measurement on $B$ with conditional states $\sigma_y$ on $X$,
the increase in mean purity is
\begin{equation}\label{eq:puritygain}
 \E\Tr\sigma_y^2-\Tr\sigma^2=\E\|\sigma_y-\sigma\|_{\HS}^2 ,
\end{equation}
since $\E\sigma_y=\sigma$.

Choose with equal probability one of the following measurements on the
chosen subspace, adding in each case the complementary projection as a
single outcome. The basis measurement contributes at least
$\sum_{i\in I:p_i>0}\|D_{ii}\|_{\HS}^2/p_i$ before mixing. Rows of
zero probability vanish by positivity. For the other measurement take
the effects $4^{-|I|}zz^*$, one for each vector $z$ whose entries on $I$
are fourth roots of unity and which vanishes elsewhere. These effects
sum to the projection onto the chosen subspace. Each has probability
$w4^{-|I|}$ and the conditional difference is
$w^{-1}\sum_{i,j\in I}\bar z_i z_jD_{ij}$. For $i\ne j$ the characters
$\bar z_i z_j$ are orthonormal on the finite product group and
orthogonal to constants. The contribution is therefore at least
\[
 \frac1w\left(\left\|\sum_{i\in I}D_{ii}\right\|_{\HS}^2+
                 \sum_{i\ne j\in I}\|D_{ij}\|_{\HS}^2\right).
\]
Mixing the two measurements gains at least
$(\|D\|_{\HS}^2-\eps)/2$.

At a given history take a maximizing $j$ in $d_r$, and apply this
construction to $\xi=\omega_j$ with $B$ the last $j-1$ of these slots.
Measure and discard those slots in the full state. Slices of vectors in
$\V_s$ belong to $\V_{s-j+1}$; after a general effect the partial trace
is a positive sum of such sliced rank-one operators. Thus support is
preserved conditionally. The remaining slots are symmetric and their
one-site marginal has the preceding one as conditional mean.

Perform $T$ steps. Before step $a$ there are at least
$n-(a-1)(r-1)\ge r$ slots and at least one survives the final step.
The gains telescope by \eqref{eq:puritygain} to at most $1-P$.
Select a premeasurement step uniformly and retain its history. All
branchings are finite, and averaging the gain bounds gives exactly
\eqref{eq:ensemble}.

\subsection{From a local constraint to a one-site inequality}
Let $S$ be any nonempty family of unit vectors in $X$. Write
$F_S(\sigma)=\sup_{s\in S}\langle s,\sigma s\rangle$ and
$b(v)=F_S(vv^*)$. Suppose a positive contraction $R$ on $r$ slots
annihilates the support of $\omega$ in every placement and satisfies
\begin{equation}\label{eq:rejection}
 \langle z^{\otimes r},Rz^{\otimes r}\rangle\ge c(1-b(z)),
 \qquad \|z\|=1,\quad 0<c\le1.
\end{equation}
The annihilation holds on every conditional support used above:
contractions on other slots commute with the placed operator.

\begin{proposition}\label{prop:transfer}
For a unit $v$ put $h=\langle v,\sigma v\rangle$, $b=b(v)$ and
\[
 u=\sqrt{2(1-P)/T},\qquad C=1+(r-1)/\sqrt c,\qquad K=2^r(r-1)/\sqrt c .
\]
Under \eqref{eq:rejection} and the placement hypothesis,
\begin{align}
 h&\le b+\min\{(Cu)^{1/r},\,Cu/b^{r-1}\},\label{eq:transfer}\\
 1-b&\le2(1-h)+2K^2u^2,\label{eq:transfer2}\\
 b\ge\tfrac12\quad&\Longrightarrow\quad
       \sqrt{1-b}\le\sqrt{1-h}+Ku.\label{eq:transfer3}
\end{align}
Omit the quotient at $b=0$. In particular
\begin{equation}\label{eq:one-site}
 1-F_S(\sigma)\le(3+4K^2/T)(1-P).
\end{equation}
If the lower bound in \eqref{eq:rejection} is instead
$c(1-b(z))^\beta$ with $0<\beta\le r$, then
$h\le b+((r-1)u/\sqrt c)^{1/r}+\sqrt u$.
\end{proposition}

\begin{proof}
In one branch write $d'=d_r(\omega')$ and denote the leading two
eigenvalues of $\sigma'$ by $\alpha,\alpha_2$ in decreasing order,
with zero padding. Let $q$ be a leading unit eigenvector. Testing the
difference $\omega'_2-\sigma'\otimes\sigma'$ on the antisymmetric
pair of the first two eigenvectors gives $\alpha\alpha_2\le d'$;
in dimension one the assertion is immediate. As every state has
Hilbert--Schmidt norm at most one, telescoping tensor products gives
$\|\sigma'^{\otimes r}-\omega'_r\|_{\HS}\le(r-1)d'$. Apply $\sqrt R$
on the left and test on $q^{\otimes r}$ to obtain
\begin{equation}\label{eq:leading}
 \alpha^r\sqrt{c(1-b(q))}\le(r-1)d'.
\end{equation}
Put $t=|\langle v,q\rangle|^2$ and $h'=\langle v,\sigma'v\rangle$.
The operator norm of the difference of unit ray projections is the
square root of their infidelity. Comparing $q$ to approximating rays
in $S$ yields $t-b\le\sqrt{1-b(q)}$. Thus
\begin{equation}\label{eq:branch}
 h'\le\alpha t+\alpha_2(1-t)
 \le b+\alpha\sqrt{1-b(q)}+\alpha_2
 \le b+Cd'/\alpha^{r-1}.
\end{equation}
If $h'>b$, then both $h'-b$ and $b$ are at most $\alpha$.
Use these two bounds separately in \eqref{eq:branch}, average by
\eqref{eq:ensemble} and concavity, and send $\eps\downarrow0$. This
proves \eqref{eq:transfer}. For the power variant weaken the exponent
to $r$, take an $r$th root in the corresponding \eqref{eq:leading}
and use $\alpha_2\le\sqrt{d'}$.

If $h'>1/2$, then $t>1/2$ and $h'\le t$, since
$\alpha+\alpha_2\le1$ and $\alpha\ge\alpha_2$. Also $\alpha>1/2$.
The triangle inequality for ray projections and \eqref{eq:leading}
imply
\[
 \sqrt{1-b}\le\sqrt{1-t}+\sqrt{1-b(q)}
            \le\sqrt{1-h'}+Kd'.
\]
For $h'\le1/2$ the bound $1-b\le2(1-h')$ is automatic, and the
unsquared inequality holds if $b\ge1/2$. Squaring where needed,
averaging and removing the slack proves \eqref{eq:transfer2} and
\eqref{eq:transfer3}. Take $v$ a leading eigenvector of the original
$\sigma$. Then $h\ge P$ and $F_S(\sigma)\ge h b(v)$. Apply
\eqref{eq:transfer2} to get \eqref{eq:one-site}.
\end{proof}

For comparison, a direct bound is
$1-F_S(\sigma)\le(1+r/c)(1-P)$. Indeed
$\langle v^{\otimes r},\omega_r v^{\otimes r}\rangle\ge1-r(1-P)$
for a leading $v$, by the projection union bound. Since $R\le I-\omega_r$,
\eqref{eq:rejection} applies. This is the short argument used in
Section~\ref{sec:phase}; it does not supply the decay in $T$ in
\eqref{eq:transfer}--\eqref{eq:transfer3}.

\subsection{Moment roots at the actual peak}
Return to \eqref{eq:sumspace} and let $P_n$ be its orthogonal projection.
Then $b$ in \eqref{eq:window} is $b(h)>0$ by Fourier uniqueness.
The conditional expectation of $h^{\otimes n}$ given the sum $x$ of
independent standard Gaussians is
$(h\gamma_1)^{*n}(x)/\gamma_n(x)$. Its squared norm is the right side of
\eqref{eq:convmoment}. On the other hand Plancherel in $\xi$ applied
to the $n$-fold convolution of $e^{u\cdot x}h\gamma_1$ gives
\[
 \int Q(u,\xi)^n\,d\xi
 =(2\pi)^d\int e^{2u\cdot x-2n|u|^2}
                    |(h\gamma_1)^{*n}(x)|^2\,dx .
\]
The tilted function is in $L^1\cap L^2$ by Cauchy--Schwarz and
boundedness of $e^{2u\cdot x}\gamma_1(x)$. Integration in $u$ contributes
$(\pi/(2n))^{d/2}e^{|x|^2/(2n)}$. Including $(n/\pi)^d$ gives precisely
the reciprocal density. Thus \eqref{eq:convmoment} holds and
\[
 b^n\le R_n^n=\|P_n h^{\otimes n}\|^2\le1 ,
\]
where the lower bound tests against powers of $S$.

For any state on $\V_j$ let $h_*=\langle h,\sigma h\rangle$. For $j\ge2$
take $r=2$, $R=I-P_2$ and $c=1/4$ from \eqref{eq:coherent}.
Every pair has the required support. With $T=j-1$, $C=3$, $K=8$,
\eqref{eq:transfer} gives
\[
 h_*\le b+\min\{3j^{-1/4},6/(b\sqrt j)\}.
\]
For $b\ge1/2$, $P\ge h_*^2$ and \eqref{eq:transfer3} give
\[
 \sqrt{1-b}\le(1+16/\sqrt{j-1})\sqrt{1-h_*},
 \qquad h_*-b\le32(1-b)/\sqrt{j-1},
\]
using $1-(1+x)^{-2}\le2x$. At $j=1$ use $h_*\le1$.

Contract $P_n h^{\otimes n}$ successively with $h$ in each slot. Put
$p_n=\|P_nh^{\otimes n}\|^2>0$. The squared norms start at $p_n$ and
end at $p_n^2$, hence the product of their successive ratios is $p_n$.
Each ratio is $h_*$ for the normalized vector before contraction,
which lies in the corresponding $\V_j$. The geometric mean $R_n$
is at most the arithmetic mean of these ratios. Since
$\sum_{j\le n}j^{-z}\le n^{1-z}/(1-z)$ for $0<z<1$, the first two
errors average to at most $4n^{-1/4}$ and $12/(b\sqrt n)$, respectively.
At high peak the error is at most
\[
 \frac{1+64\sqrt{n-1}}{n}(1-b)\le\frac{70(1-b)}{\sqrt n}.
\]
This proves Theorem~\ref{thm:conditioning}. The reference value in the
estimate is the actual peak of the given vector. For stability of
generalized Wehrl functionals relative to their coherent-state optima,
see Frank, Nicola and Tilli \cite[Theorem~3]{FNT}.

\section{From averaged localization to a stopping time}\label{sec:localization}

We turn to Theorem~\ref{thm:weyl}. Throughout the proof $1<p<2$ is
fixed, $q=p'$, and all constants in the comparison depend only on $p$.
We suppress the trace subscript when it is clear from the argument.

\subsection{A direct proof for even dual exponents}
When $q=2m\ge4$, multiplication of integrated symbols and evaluation
at zero give
\[
 \|T_J f\|_q^q=C_p^{-dq}\Lambda_J(f^*,f,\ldots,f^*,f),
 \qquad f^*(x)=\overline{f(-x)} .
\]
For Schwartz symbols this is the trace of the $m$th power of
$(T_J f)^*T_J f$. Theorem~\ref{thm:young} then gives boundedness,
and the identity extends by density. Here $k=q$ and $t_i=1/q$;
the single-packet shape is $L/\sqrt q$ for a Young shape $L$.
Taking one even slot of any compatible tuple bounds the single-packet
cost. Conversely, from a single trial with center $a$ choose alternating
centers $-a,a$ and multiply its shape by $\sqrt q$. For every slot
$\ell_i(B)=-a^tJLB$; one common slope absorbs this correction and the
constant phases can be matched. Thus the two infima are comparable
with constants depending on $q$. Since $1-x^q\asymp_q1-x$ on $[0,1]$,
this proves \eqref{eq:weyl-comp} for these exponents.

\subsection{The inputs for general exponents}
In the conventions of Qiu and Xiong \cite[(3)--(5)]{QX} the deformation
parameter is $\theta=2J$. Their Theorems~1.1 and 4.3, in particular
(30) of version~3, give for every complex $f\in L^p(\R^d)$
\begin{align}
 \|T_J f\|_q&\le\|f\|_p,\label{eq:sharp}\\
 \left(\frac{pA}{\pi}\right)^{d/2}
 \int\|T_J(f e^{-A|\cdot-s|^2})\|_q^p\,ds
 &\ge\|T_J f\|_q^p\qquad(A>0).\label{eq:localize}
\end{align}
The left side of \eqref{eq:localize} is nondecreasing from the right
side to $\|f\|_p^p$. The factor $C_p^{-dp}$ scales both sides alike.
These results allow arbitrary rank, including zero. The other analytic
input, a trace Taylor estimate, is specified in
Section~\ref{sec:taylor}.

The deficit and $D^{\mathrm H}$ are invariant under phase, modulation
and translation. Characters induce trace-preserving automorphisms,
and translation by $a$ is left multiplication by $U_J(a)$ after
modulation by $e^{-ia^tJx}$. Under $f\mapsto|\det L|^{1/p}f(L\cdot)$
replace $J$ by $L^tJL$. Indeed $U_{L^tJL}(x)\mapsto U_J(Lx)$ is
implemented by unitary change of variables on the regular spaces.
The image trace is $|\det L|^{-1}$ times the original trace by
evaluation at zero. The transformed integrated symbol maps to
$|\det L|^{-1/q}\U_J(f)$, so the norms agree. All these changes act
bijectively on the trials of \eqref{eq:hcost}.

\subsection{A global reduction}
Suppose \eqref{eq:weyl-comp} holds for $D^{\mathrm H}_J(f)\le\eps_p$
with $0<\eps_p<1$ independent of $d,J$. We show that this suffices.
Start with a continuous compactly supported unit input. Draw $X$ with
density $|f|^p$, take independent standard Brownian motion $B_t$ and
observe $Y_t=tX+B_t$. Use only the filtration of the observations.
Put
\begin{equation}\label{eq:posterior}
 f_t(x)=Z_t^{-1/p}f(x)e^{(x\cdot Y_t-t|x|^2/2)/p},\qquad
 Z_t=\int |f(x)|^p e^{x\cdot Y_t-t|x|^2/2}\,dx .
\end{equation}
The conditional density of $X$ is $|f_t|^p$. On each finite grid ending
at $t$, the drift likelihood relative to the Brownian increments
telescopes to $e^{x\cdot Y_t-t|x|^2/2}$. Increasing grids exhausting
the rational times and $t$ give the assertion by continuity.

Given the observations through time $t$, the next increment divided
by $h>0$, namely $s=(Y_{t+h}-Y_t)/h$, has density
\[
 (h/(2\pi))^{d/2}\|u_s\|_p^p,\qquad
 u_s=f_t e^{-h|\cdot-s|^2/(2p)} .
\]
Indeed conditional on $X$ this observation is $N(X,I_d/h)$.
Completing squares in \eqref{eq:posterior} gives
$f_{t+h}=u_s/\|u_s\|_p$. Thus
\[
 \E[\|T_Jf_{t+h}\|_q^p\mid\F_t^Y]
 =(h/(2\pi))^{d/2}\int\|T_Ju_s\|_q^p\,ds
 \ge\|T_Jf_t\|_q^p
\]
by \eqref{eq:localize} at $A=h/(2p)$. The outer power $p$ cancels
the posterior normalization. In particular
$1-\|T_J f_t\|_q^p$ is a bounded supermartingale.

The paths are $L^p$-continuous by compact support. The square root
of \eqref{eq:hcost} is continuous because it is distance from
$(\M_p f,0)$ to a fixed set of pairs in a Hilbert direct sum.
Almost surely $Y_t/t\to X$ and $f(X)\ne0$. In coordinates
$x=Y_t/t+\sqrt{p/t}\,z$ the transformed unit function is the normalization
of $f(x)e^{-|z|^2/2}$, hence converges in $L^p$ to $(\sgn f(X))g$
by dominated convergence. The transformed twist is $(p/t)J$. Therefore
$D^{\mathrm H}_J(f_t)\to0$ almost surely for each fixed $d,J$.

When the initial cost exceeds $\eps_p$, stop at the first time $\zeta$
it reaches $\eps_p$. This is an almost surely finite stopping time and
the cost there is exactly $\eps_p$. The local lower bound yields
\[
 1-\|T_Jf\|_q^p
 \ge \E\big[1-\|T_Jf_\zeta\|_q^p\big]\gtrsim_p\eps_p .
\]
For the first inequality round $\zeta$ capped at an integer upwards on
dyadic grids, use discrete sampling and pass to the two limits by
continuity and bounded convergence. Now $1-x\le1-x^p\le p(1-x)$
on $[0,1]$. This gives the required global lower estimate, and the
upper estimate outside the neighborhood follows from the bound one.
Normalized $L^p$ approximation extends the reduction to all inputs.

\section{Gaussian powers and the trace Hessian}\label{sec:powers}

After a change to Gaussian coordinates write $M$ for the form,
$m=\|M\|_{\HS}$ and $A=T_Mg$. We shall work with small $m$.
The exact Gaussian formula requires only $\|M\|_{\op}<1$.

\subsection{The Gaussian semigroup}
Let $\varphi_u$ be the density of $N(0,uI)$ in the indicated space.
Then $C_p^{-d}g=a_d\varphi_1$ with $a_d=(2\pi q)^{d/(2q)}$.
By an orthogonal change of coordinates decompose $M$ into null
directions and planes $\mu J_0$, with
$J_0=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
$0<\mu<1$. On a plane,
\begin{equation}\label{eq:plane}
 \varphi_u*_{\mu J_0}\varphi_v
   =(1+\mu^2uv)^{-1}\varphi_{(u+v)/(1+\mu^2uv)} .
\end{equation}
Indeed given ordinary sum $z$, the first summand has mean $uz/(u+v)$
and covariance $uvI/(u+v)$. Averaging its phase gives
$e^{-\mu^2uv|z|^2/(2(u+v))}$, proving the formula including the factor.

For $s>0$ set
\[
 z_\mu=\operatorname{artanh}\mu,\qquad
 v_s(\mu)=\frac{\tanh(sz_\mu)}{\mu},\qquad
 d_s(\mu)=\frac{\cosh(z_\mu)^s}{\cosh(sz_\mu)}.
\]
Then $A^s$ has symbol $a_d^s$ times the product of
$d_s(\mu)\varphi_{v_s(\mu)}$ on the planes and $\varphi_s$ in the
null directions. By \eqref{eq:plane} and hyperbolic addition the proposed
symbols form a semigroup and at $s=1$ give $A$. Each resulting operator
is the square of its self-adjoint half-time operator. Uniqueness of
positive roots identifies rational powers, and continuity in $L^1$ of
the symbols, hence in operator norm, gives all real $s>0$.

Evaluating the symbol at zero, each null direction contributes one and
each plane contributes $q d_q(\mu)/v_q(\mu)$. Thus
\begin{equation}\label{eq:gaussian-cost}
 \tau A^q=\prod_\mu\frac{2q\mu}{(1+\mu)^q-(1-\mu)^q}
 =1-\frac{(q-1)(q-2)}{12}m^2+O_q(m^4).
\end{equation}
Indeed the plane factor is
$1-(q-1)(q-2)\mu^2/6+O_q(\mu^4)$. Sum logarithms using
$m^2=2\sum_\mu\mu^2$ and $\sum_\mu\mu^4\le m^4/4$; the error is
independent of the number of planes. In particular the deficit has
strictly positive quadratic cost in $m$.

\subsection{Trace and fiber norms}\label{sec:fibers}
On a plane the operators
\[
 W(x,y)u(t)=e^{2i\mu y(t+x/2)}u(t+x)
\]
multiply with phase $e^{i\mu(xy'-yx')}$. For symbol $F$ their integrated
kernel is
\[
 K_F(t,t')=\int F(t'-t,y)e^{i\mu y(t+t')}\,dy .
\]
The change to $t'-t,(t+t')/2$ has absolute Jacobian one. Plancherel at
frequency $2\mu$ times the second variable gives
$\|K_F\|_{\HS}^2=(\pi/\mu)\|F\|_2^2$ for ordinary trace, onto the kernel
space by inverse Fourier transformation. For Schwartz symbols integration
on the diagonal gives $(\pi/\mu)F(0,0)$.

Take tensor products of these maps and the ordinary Fourier transform
in the $d_0$ null directions. The resulting unitary identification of
the symbol $L^2$ space with the space of Hilbert--Schmidt fields uses
\[
 w\Tr,\quad w=\prod_\mu(\mu/\pi),\qquad
 d\nu_0(\xi)=\frac{d\xi}{(2\pi)^{d_0}} .
\]
The cocycle identity intertwines twisted left multiplication with
fiberwise left multiplication. Finite-rank kernels and scalar multipliers
in the null frequencies generate the corresponding left multiplication
algebra by density. The squared $L^2$ identity identifies the trace,
first on products of $L^2$ symbols by polarization, then by normality.
Thus tracial $q$th powers are integrated Schatten $q$th powers with the
indicated weights. With no planes the fibers are scalar, and with no
null directions there is a single fiber.

\subsection{Taylor expansion with arbitrary trace weights}\label{sec:taylor}
For $B$ in the tracial $L^q$ space set $H=(B+B^*)/2$,
$K=(B-B^*)/(2i)$. We need the following expansion at the positive $A$
above, for $\|A\|_q,\|B\|_q\le1$:
\begin{equation}\label{eq:taylor}
 \frac{\tau|A+B|^q-\tau A^q}{q}
 =\re\tau A^{q-1}B+\tfrac12 Q_A(B)+O_q(\|B\|_q^{\min(q,3)}).
\end{equation}
Here the quadratic form is a sum in a spectral basis of $A$, integrated
with the trace weights. With eigenvalues $a,b$ at indices $i,j$ its
summands are
\begin{equation}\label{eq:divided}
 \frac{a^{q-1}-b^{q-1}}{a-b}|H_{ij}|^2+
 \frac{a^{q-1}+b^{q-1}}{a+b}|K_{ij}|^2 ,
\end{equation}
with continuous extensions, both zero at $a=b=0$.

We give the trace-scale details of this use of Potapov and Sukochev.
In ordinary Schatten class take the integer $\ell<q\le\ell+1$.
Their Theorem~15 and (21) in \cite{PS} give the expansion of the trace
power through degree $\ell$ with remainder $O_q(\|B\|_q^q)$ on bounded
balls. For uniformity, in the proof on pp.~35--37 the estimate comes
from Theorem~13 and Remark~14 there. More explicitly, put
$\alpha=q-\ell$. There are $\ell-1$ operator slots besides the
perturbation, all with exponent $q$. The strict condition is
$\ell/q<1$ and the target reciprocal exponent is
$(\alpha+\ell-1)/q=1-1/q$. On a fixed spectral interval use a smooth
cutoff of $|x|^q$ equal to it there; the $\ell$th derivative is
$\alpha$-H\"older and for $\alpha<1$ its order-zero dyadic norm is
summable by this regularity and compact support. At $\alpha=1$ the
Lipschitz assertion of Remark~14 applies, in particular at $q=3$.
The final difference in the dual class has norm
$O_q(\|B\|_q^{q-1})$. Pairing with $B$ gives the stated remainder.
The estimates hold in one infinite Schatten space, so zero padding
does not introduce matrix size. For non-self-adjoint arguments apply
the result to the real-linear dilation
\[
 \mathfrak d(B)=\begin{pmatrix}0&B\\B^*&0\end{pmatrix}
\]
with \emph{half} the doubled trace, since
$\Tr|\mathfrak d(B)|^q=2\Tr|B|^q$.

For arbitrary norms divide both arguments by
$\|A\|_q+\|B\|_q$ when nonzero and use homogeneity. The remainder remains
$O_q(\|B\|_q^q)$. For $1\le j\le\ell$ the degree-$j$ bound is
\begin{equation}\label{eq:homogeneous}
 C_q\|A\|_q^{q-j}\|B\|_q^j .
\end{equation}
This follows from \cite[Theorem~17]{PS} and trace H\"older, or by
interpolating the Taylor polynomial for unit $A,B$ at $\ell+1$ fixed
small multiples of $B$ and rescaling. At $A=0$ the coefficients vanish.
Replacing $\Tr$ by $w\Tr$ multiplies the bound in \eqref{eq:homogeneous}
by $w^{(q-j)/q+j/q}=w$, and the full remainder by $w$. For the weighted
fiber norms $a_\xi,b_\xi$ we have
\[
 \int a_\xi^{q-j} b_\xi^j\,d\nu_0(\xi)
 \le\|A\|_q^{q-j}\|B\|_q^j .
\]
The remainder integrates to $O_q(\|B\|_q^q)$, and the terms of degree
at least three cost $O_q(\|B\|_q^3)$ on the global unit balls.
No bound on the ordinary norm of an individual fiber is needed.

For the formula for $Q_A$, diagonalize $\mathfrak d(A)$ into $A,-A$.
Then $\mathfrak d(B)$ has diagonal blocks $H,-H$ and off-diagonal
blocks $-iK,iK$. The trace gradient after division by $q$ uses
$x|x|^{q-2}$. Its derivative in a diagonal basis has entries given by
the divided differences, first for polynomials by differentiation,
then by uniform approximation of this $C^1$ function and its derivative
on bounded intervals. Pairing with the variation and taking half trace
gives \eqref{eq:divided}. For the Gaussian $A$ the plane operator is
fixed up to a positive scalar depending on the null frequency, so one
spectral basis suffices. Finite-rank compressions in it converge in
Schatten norm. The bound \eqref{eq:homogeneous} and polarization give
continuity in $B$, proving \eqref{eq:taylor} in the stated setting.

\subsection{A commutator comparison}
Let $s=(q-2)/2>0$. Replace the two coefficients of \eqref{eq:divided}
by
\[
 (q-1)(a^{2s}+b^{2s})/2,\qquad (a^{2s}+b^{2s})/2,
\]
respectively. Each error is bounded by $C_q(a^s-b^s)^2$. To see this
take $a=1$, $b=x\in[0,1]$ by symmetry and homogeneity. The errors are
\[
 \frac{1-x^{q-1}}{1-x}-(q-1)\frac{1+x^{q-2}}2,\qquad
 \frac{(1-x)(1-x^{q-2})}{2(1+x)} .
\]
Both are continuous down to zero and vanish to second order at one;
their ratios to $(1-x^s)^2$ tend at one to
$-(q-1)(q-3)/(3(q-2))$ and $1/(q-2)$, respectively.
Thus $Q_A(B)$ differs from
\[
 (q-1)\tau A^{2s}H^2+\tau A^{2s}K^2
\]
by at most $2C_q$ times the sum, for $V=H,K$, of
\begin{equation}\label{eq:commutator}
 \tau A^{2s}V^2-\tau A^s V A^s V
 =\tfrac12\|[A^s,V]\|_2^2 .
\end{equation}
Indeed the entrywise squared differences give the commutator norm;
tracial cyclicity gives the identity. The products lie in the required
classes since $s/q+1/q=1/2$. It remains to compare the two orderings
on the particular variations arising from symbols.

\section{The local Weyl estimate}\label{sec:local}

Write $d\nu=g^p\,dx$, the $N(0,I_d/p)$ law, $r=p-1=1/(q-1)$,
and $B(h)=T_M(gh)$. In this section function norms are for $\nu$
unless another measure is displayed.

\begin{lemma}\label{lem:correlation}
For $m$ sufficiently small in terms of $p$,
\begin{align}
 |\tau A^{q-1}B(h)-\E_\nu h|
   &\lesssim_q m^2\|h\|_p,\label{eq:first}\\
 \left|\tau A^u B(h)^* A^v B(h)-\E\overline{h(X)}h(Y)\right|
   &\lesssim_q m\|h\|_2^2,\label{eq:second}
\end{align}
where $(u,v)=(2s,0)$ or $(s,s)$ and the jointly normal $X,Y$ have
marginals $\nu$ and correlation $rI_d$. Omit a zero-time power.
\end{lemma}

\begin{proof}
Start with smooth compactly supported $h$. In the trace, multiply
the symbols and take the coefficient at zero. For the untwisted
first expression this conditions two independent normal increments
of variances $q-1,1$ to sum to zero. The second has conditional variance
$1-1/q=1/p$, and the phase of two opposite increments vanishes.
For the second expression take increments $R,-X,S,Y$ of variances
$u,1,v,1$, conditioned to sum to zero, dropping a deterministic zero.
The sign comes from the adjoint. If the variances are $t_i$,
conditioning gives covariance $\diag(t)-tt^t/q$ per coordinate before
the sign reversal. Thus both observed variances are $1/p$ and their
cross covariance after reversal is $1/q$, giving correlation $r$.
In both formulas the density of the total sum at zero cancels $a_d^q$.

In these conditional expectations the powers of $A$ insert the weight
\[
 L_*=\prod_{w,\mu} d_w(\mu)
 \frac{\varphi_{v_w(\mu)}(R_{w,\mu})}{\varphi_w(R_{w,\mu})} .
\]
The product runs over occurrences of positive-time $A$ increments of
length $w$, with plane components $R_{w,\mu}$. In \eqref{eq:second}
there is also $e^{i\Phi_*}$ with $\Phi_*$ the ordered sum of skew
products of the increments. For each fixed $1\le a<\infty$ and
sufficiently small $m$ depending on $a,q$,
\begin{equation}\label{eq:weight}
 \|L_*-1\|_a\lesssim_{q,a}m^2,\qquad
 \|\Phi_*\|_a\lesssim_{q,a}m .
\end{equation}

Indeed the even expansions of $v_w,d_w$ give
\[
 |\log L_*|\le C_q\sum_\mu\mu^2
       \left(1+\sum_w |R_{w,\mu}|^2\right).
\]
For $m>0$, divide by $\sum\mu^2$ and use convexity of the exponential
on the resulting weighted average. Each plane has a bounded Gaussian
exponential moment at some positive parameter depending only on $q$.
Consequently $\|\log L_*\|_{2a}=O_{q,a}(m^2)$ and
$\|e^{|\log L_*|}\|_{2a}=O_{q,a}(1)$ for small $m$. This proves the first
estimate. For the second, different planes contribute independent
centered quadratic polynomials multiplied by $\mu$; centering follows
from scalar cross covariances and skew symmetry. In the expansion of
an even moment $2l$, every surviving plane occurs at least twice.
Grouping equal indices and using
$\sum_\mu\mu^j\le(\sum_\mu\mu^2)^{j/2}$ for $j\ge2$ bounds the moment by
$C_{q,l}(\sum_\mu\mu^2)^l$. This gives all finite moments. For $m=0$
the assertions hold directly.

Apply H\"older with $a=q$ to the first variation. For the second,
$\|L_*e^{i\Phi_*}-1\|_a\lesssim_{a,q}m$ by \eqref{eq:weight}. Choose
$a=2/(2-p)$, so $a'=2/p$. Applying \eqref{eq:two-axis} to $|h|^{a'}$
and using $a'(1+r)=2$ gives
$\|\overline{h(X)}h(Y)\|_{a'}\le\|h\|_2^2$. This proves both bounds;
density, trace H\"older and \eqref{eq:sharp} extend them to the indicated
spaces.
\end{proof}

In particular the two traces in \eqref{eq:commutator} have the same
leading term. Indeed for $B=B(h)$ the operators $H,K$ are $B(h_+)$,
$B(h_-)$ for
\[
 h_+(x)=\frac{h(x)+\overline{h(-x)}}2,\qquad
 h_-(x)=\frac{h(x)-\overline{h(-x)}}{2i}.
\]
Write $h=u_0+iv_0$ with real $u_0,v_0$, and denote by $[j]$ the
Hermite component of degree $j$ for $\nu$. The functions $h_+,h_-$
are respectively the even part of $u_0$ plus $i$ times the odd part
of $v_0$, and the even part of $v_0$ minus $i$ times the odd part of
$u_0$. Gaussian correlation multiplies degree $j$ by $r^j$. Hence
\eqref{eq:commutator} and Lemma~\ref{lem:correlation} give, for $h\in L^2(\nu)$,
\begin{align}
 Q_A(B(h))&=Q_0(h)+O_q(m\|h\|_2^2),\label{eq:quad-approx}\\
 Q_0(h)&=\sum_{j\ {\rm even}}r^j
       \big((q-1)\|u_{0,[j]}\|_2^2+\|v_{0,[j]}\|_2^2\big)\notag\\
 &\quad+\sum_{j\ {\rm odd}}r^j
       \big(\|u_{0,[j]}\|_2^2+(q-1)\|v_{0,[j]}\|_2^2\big).
 \label{eq:quad}
\end{align}

\subsection{A chart with exact orthogonality}
Suppose $D^{\mathrm H}_J(f)$ is small. Take a trial of small cost $E$
and then a nearest packet for the Mazur distance alone. The latter
exists by the weak escape argument of Section~\ref{sec:elementary},
including escape of frequency: a minimizing sequence has nonvanishing
overlap, and the remaining orthogonal and phase parameters are compact.
The two packet images are within $2\sqrt E$ of each other, so their
moduli have affinity at least $1-2E$. For the relative shape
$S=L_{\rm old}^{-1}L_{\rm new}$ each singular value contributes a factor
in \eqref{eq:affinity} and all other factors are at most one. For
$1-2E>\sqrt{4/5}$ each singular value lies in $[1/2,2]$. Hence
\[
 \|L_{\rm new}^tJL_{\rm new}\|_{\HS}
 =\|S^t L_{\rm old}^tJL_{\rm old}S\|_{\HS}\le4\sqrt E .
\]
If the infimum is zero, keep this nearest packet fixed and let $E$
tend to zero: the function is a packet and $J=0$. Otherwise take
$E\le2D^{\mathrm H}_J(f)$ and normalize the new packet to $g$ using
Section~\ref{sec:localization}. Write $M$ for the new form and
\begin{equation}\label{eq:perturb}
 f=g(1+h),\qquad w=(\sgn(1+h))|1+h|^{p/2}-1,\qquad
 e^2=\E_\nu|w|^2 .
\end{equation}
Thus $D^{\mathrm H}_M(f)\le e^2+m^2\lesssim E$, with the original
infimum unchanged.

Differentiate the nearest target in the real $L^2$ metric, leaving the
function fixed. Center and real shape variations give all real first
and centered second degree polynomials for $\nu$; phase and modulation
give imaginary constants and linears. Thus $\re w$ is orthogonal to
degrees one and two, $\im w$ to degrees zero and one. Normalization
also gives $\E_\nu\re w=-e^2/2$.

\subsection{Coercivity for general perturbations}
Take $0<\eta<1/4$ and let $h_g=h\one_{\{|w|\le\eta\}}$. On this set
the inverse radial map gives
$h=(2/p)\re w+i\im w+O_p(\eta|w|)$; elsewhere
$|h|\le C_{p,\eta}|w|^{2/p}$. In particular
\begin{equation}\label{eq:tail}
 \|h_g\|_2\lesssim_p e,\qquad
 \|h-h_g\|_p\lesssim_{p,\eta}e^{2/p}=o_{p,\eta}(e),\qquad
 \|h\|_p\lesssim_{p,\eta}e.
\end{equation}
The projection of $\re h_g$ onto degrees zero through two and that of
$\im h_g$ onto degrees zero and one have combined norm
$O_p(\eta e)+O_{p,\eta}(e^{3/2})$. Indeed \eqref{eq:low} applies to
the omitted part of $w$, whose support has probability at most
$e^2/\eta^2$, and the linearization error has norm $O_p(\eta e)$.

The input norm identity gives
\begin{align}
 -\E_\nu\re h
 &=p^{-1}\E_\nu\big(|1+h|^p-1-p\re h\big)\notag\\
 &\ge\tfrac12\big(r\|\re h_g\|_2^2+\|\im h_g\|_2^2\big)
  +c_p\E_\nu |w|^2\one_{\{|w|>\eta\}}-O_p(\eta e^2).
 \label{eq:convexity}
\end{align}
It is also $O_p(e^2)$. In fact the pointwise remainder divided by
$p|w|^2$ has positive upper and lower bounds near $h=0$ by the Hessian
and the invertible radial derivative. It tends to $1/p$ at infinity
and is strictly positive on the intervening compact annulus by strict
convexity. Taylor expansion on the retained set yields the stated
quadratic term.

In \eqref{eq:taylor} the linear term equals
$\E_\nu\re h+O_{p,\eta}(m^2 e)$ by \eqref{eq:first}. By the quadratic
bound \eqref{eq:homogeneous}, polarization, \eqref{eq:sharp} and
\eqref{eq:tail}, replacing $B(h)$ by $B(h_g)$ in the quadratic term
costs $O_{p,\eta}(e^{1+2/p})$. Only this truncated perturbation needs
an $L^2$ estimate. Combining \eqref{eq:gaussian-cost},
\eqref{eq:taylor} and \eqref{eq:quad-approx} yields
\begin{equation}\label{eq:final}
 \frac{1-\|T_M f\|_q^q}{q}
 =\frac{(q-1)(q-2)}{12q}m^2-\E_\nu\re h
             -\tfrac12 Q_0(h_g)+o_{p,\eta}(m^2+e^2).
\end{equation}
Indeed the remaining errors are bounded by a constant times
$m^4+m^2 e+me^2+e^{\min(q,3)}$.

Off the removed degrees, the largest coefficients in \eqref{eq:quad}
are $r^3$ on real parts and $r^2$ on imaginary parts. Hence the gap
in $r\|\re h_g\|_2^2+\|\im h_g\|_2^2-Q_0(h_g)$ is at least
$\min(r-r^3,1-r^2)>0$ there. The removed components cost at most
$O_p(\eta^2 e^2)+o_{p,\eta}(e^2)$. On the retained set $|h_g|\asymp_p|w|$,
and \eqref{eq:convexity} controls the full squared mass of $w$ on its
complement. Choosing $\eta$ small first and then $m^2+e^2$ small gives
a lower bound by a positive multiple of $m^2+e^2$ in \eqref{eq:final}.
The upper bound follows from the same formula and
$-\E_\nu\re h=O_p(e^2)$.

Since $1-x^q\asymp_q1-x$ for $0\le x\le1$, this proves the local
comparison. Section~\ref{sec:localization} proves the global one.
The case of zero cost above and \eqref{eq:gaussian-cost} characterize
equality; taking shapes $\eps I$ gives sharpness for every fixed form.
Equation \eqref{eq:inverse} gives the asserted $L^p$ estimate.

\section{Sharp powers and the boundaries of the estimates}\label{sec:limits}

\subsection{The powers of the norm errors}
The obstacles to improving the powers in the untwisted Young inequality
are classical; see Christ \cite[Proposition~3]{CY} for the obstruction
above two and Bennett and Christ \cite[Propositions~3.4 and 3.6]{BC}
for the general Brascamp--Lieb setting. We give examples in the present
metrics.

In dimension one with $J=0$ multiply $g$ in \eqref{eq:single} by
$e^{itx^2/2}$, or multiply one member of an extremizing Young tuple
by that phase. The squared Mazur cost is $O(t^2)$ by the Gaussian
fourth moment, hence so is the relative deficit. If $\phi$ is the
phase of this modified input, then
\[
 \phi(x+1)\phi(x-1)\overline{\phi(x)}^{\,2}=e^{it}.
\]
For every competing Gaussian phase the left side is one. Telescoping
the four factors and integrating on $[-1,1]$ bounds $|e^{it}-1|$
by a constant times the $L^p([-2,2])$ phase error. The input modulus
is bounded below there, and
$|\sgn f-\sgn u|\le2|f-u|/|f|$ where $f\ne0$. Thus the norm error is
at least a constant times $|t|$ for small $t$. This proves optimality
of the square-root exponent in Theorem~\ref{thm:weyl} and for every
Young factor with $p_i\le2$.

\pagebreak[2]
For $p_i>2$ replace one packet density $G_i$ by
$(1-\eps)G_i+\eps\one_{[R,R+1]}$, $R=1/\eps$, and take its $1/p_i$
power, keeping the remaining positive optimizers. The squared Mazur
cost is at most $2\eps$ by the square-root inequality. The $L^{p_i}$
distance to every normalized modulated Gaussian is at least
$c\eps^{1/p_i}$. Otherwise a sequence improving this order would
converge in modulus to $G_i^{1/p_i}$ in $L^{p_i}$, hence in density
in $L^1$ and in square root in $L^2$. Formula \eqref{eq:affinity} keeps
the centers and widths bounded with widths bounded away from zero.
The competitor's mass on $[R,R+1]$ is then $o(\eps)$, contradicting
the reverse triangle inequality there. This proves the remaining
optimality assertion of Theorem~\ref{thm:young}.

\subsection{Accumulation across planes}
For $q=4$ and integer $N\ge2$ take $N^2$ planes of strength $1/N$
and use the literal Gaussian $f=g$ of \eqref{eq:single}. Then
\[
 \|J\|_{\op}=1/N,\qquad \|J\|_{\HS}^2=2,\qquad
 \|T_Jg\|_4^4=(1+N^{-2})^{-N^2}\le\tfrac12
\]
by \eqref{eq:gaussian-cost} and the binomial theorem. The four alternating
Young factors are the same real even Gaussian. Their normalized form
is this fourth power; in \eqref{eq:packets} their shape is $L=2I$,
so the trial operator norm is $4/N$. Thus operator norm alone misses
a fixed loss in both problems.

The phase correction in \eqref{eq:packets} also has a direct test.
At zero twist with exact Gaussian moduli and slopes $\eta_i$ the
deficit is exactly $1-e^{-V/2}$, with $V$ given by \eqref{eq:sync}.
For nonzero twist, the centers $a,-a,0,\ldots,0$ with $a^tJL\ne0$
give equal nonzero linear corrections on the first two slots and zero
on the others. Without those corrections the variance of the residual
linear phase grows quadratically as the centers are dilated.

\subsection{A fixed fraction of the sharp value}
For each fixed tuple, \emph{some} fixed positive fraction of the sharp
value fails to force any nonvanishing overlap with a single packet.
Take $J=0$, $d=1$, $R=m^3>2(k-1)$, and set
\[
 f_i=m^{-c_i}\sum_{j=1}^m\one_{[jR,jR+1]}\quad(i<k),\qquad
 f_k=((k-1)^2m)^{-c_k}
       \sum_{j=1}^{(k-1)m}\one_{[-jR-(k-1),-jR]} .
\]
The norms are one and every choice of the first $k-1$ intervals
contributes on its entire unit box. Thus
$\Lambda_0=(k-1)^{-2c_k}$, giving the fraction
$(k-1)^{-2c_k}/A_{\pp}$ and all weaker thresholds.

The overlap of $\M_{p_1} f_1$ with any modulated Gaussian square root
tends uniformly to zero. For standard deviation at least $m^2$ use the
supremum bound $O(1/m)$ against the $L^1$ norm $\sqrt m$. Otherwise the
interval of radius $R/3$ about the center meets at most one input
interval for large $m$. Its contribution is at most $m^{-1/2}$ by
Cauchy--Schwarz, and the rest is bounded by the square root of the
standard Gaussian tail beyond $m/3$.

\subsection{Symmetry and the sum constraint}
The unit vector $q(x)=\sgn(x)$ for one real Gaussian coordinate gives
a symmetric tensor $q^{\otimes N}$ with pure one-site marginal. But
$q^{\otimes2}\notin\V_2$: given a nonzero sum $x+y$, the independent
difference $x-y$ has positive probability on either side of the
threshold $|x-y|=|x+y|$ in absolute value, giving both signs of $xy$.
Thus $b(q)<1$, since otherwise powers of phase-adjusted exponentials
would converge to this square in the closed space $\V_2$. The support
condition in \eqref{eq:one-site} carries information beyond symmetry.

\end{document}